\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
  urlcolor=urlgreen,bookmarksnumbered=true,bookmarksdepth=2,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\ch}{\left(\frac p3\right)}
\allowdisplaybreaks[1]
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\makeatletter
\let\setresearchauthors\@setauthors
\renewcommand{\@setauthors}{\setresearchauthors
  \par\nobreak\vskip-2pt\centerline{\normalfont\small\itshape Research Manuscript}\nobreak\vskip1pt}
\makeatother
\date{December 27, 2026}
\title[Delannoy transforms and weighted binomial sums]{Delannoy transforms and weighted binomial convolutions modulo prime powers}
\subjclass[2020]{Primary 11A07, 11B65. Secondary 05A10, 11T24}
\keywords{Supercongruence, Delannoy polynomial, finite logarithm, binomial transform, Legendre polynomial}
\hypersetup{pdftitle={Delannoy transforms and weighted binomial convolutions modulo prime powers},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\begin{document}
\begin{abstract}
We prove the congruences in Conjectures 6.4 and 6.6 of Z.-W. Sun on dual sequences and Conjecture 48 of his 2019 list. An endpoint identity gives an integral weighted Delannoy transform. For its unweighted companion a logarithmic pairing on a cubic curve identifies two binomial tails and gives vanishing modulo the prime cube at inert primes. A diagonal calculation treats the square transforms. For the weighted convolutions a Wronskian evaluates the first correction to a product of Legendre polynomials.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction and main results}
A truncation of a product of two series leaves a triangular sum. In the questions of Z.-W. Sun \cite[Conjectures 6.4 and 6.6]{sun} and \cite[Conjecture 48]{list}, the boundary of this triangle determines which transformations survive the truncation. In a weighted Delannoy sum a factor cancels the interior denominator. In a second family, differentiation isolates the boundary of a binomial convolution.

Binomial coefficients use falling factorials. Put
\[
 d_k(x)=\sum_{j=0}^k\binom kj\binom xj2^j,\qquad
 L_N(x)=\sum_{k=0}^{N-1}\binom xk d_k(x),\qquad
 W_N(x)=\sum_{k=0}^{N-1}(4k-3x)\binom xk d_k(x).
\]
We take $p>3$ prime unless otherwise specified. Write $h=(p-1)/2$, use Legendre symbols, and set $q_p(u)=(u^{p-1}-1)/p$ for integers prime to $p$.

\begin{introtheorem}\label{A}
For $N\ge1$ and $x\ne0$ one has
\[
 \frac{W_N(x)}N=(-1)^{N-1}\binom xN
 \left[d_N(-x)+\frac{2N-x}x\bigl(d_N(-x)-d_{N-1}(-x)\bigr)\right].
\]
In particular,
\[
 W_p(-1/3)\equiv\frac p6\left(3\ch-1\right)\pmod{p^2},\qquad
 \frac{3^{3N-4}}N W_N(-1/3)\in\mathbb Z \quad(N>1).
\]
For the unweighted sum one has
\[
 L_p(-1/3)\equiv
 \begin{cases}
 2X-p/(2X)\pmod{p^2}&p=X^2+3Y^2,\quad X\equiv1\bmod3,\\
 0\pmod{p^3}&p\equiv2\bmod3.
 \end{cases}
\]
\hfill\hyperref[weight]{\textup{Proof}}
\end{introtheorem}

Section~\ref{weight} proves this result. The split formula is proved in Section~\ref{split}. Section~\ref{inert} gives the next inert digit in Proposition~\ref{inertprop}, reduced further in Proposition~\ref{short} to a sum through $\lfloor p/6\rfloor$. Proposition~\ref{dualtails} gives an alternative comparison between two ordinary binomial rows. Proposition~\ref{tailthm} proves the comparison using an alternating pairing, completing \cite[Conjecture~6.4]{sun}. We include the finite reversal from \cite[Lemma 3.1]{disc}. Section~\ref{squares} treats the related sums of squares in \cite[Conjecture~6.6]{sun}.

For the second application put $B_j=\binom{2j}j$, $c_j=B_j/4^j$ and
\[
 p_n(x)=\sum_{k=0}^n B_k^2 B_{n-k}x^{n-k},\qquad
 U_p(y)=\sum_{n=0}^{p-1}\frac{p_n(4y)}{16^n}.
\]
\begin{introtheorem}[Sun's Conjecture 48]\label{B}
Coefficientwise in $\Zp[y]$,
\[
 U_p(y)\equiv(-1)^h(1-y)^h
       \left(1+\frac p2\sum_{j=1}^h\frac{y^j}j\right)\pmod{p^2}.
\]
Consequently the first sum in \cite[Conjecture~48]{list} satisfies
\[
 \sum_{n=0}^{p-1}\frac{p_n(1)}{16^n}
 \equiv\ch\left(1-\frac p4q_p(3)\right)\pmod{p^2}.
\]
The two weighted sums satisfy
\begin{align*}
 \sum_{n=0}^{p-1}\frac{B_n p_n(-2)}{96^n}
 &\equiv\begin{cases}
 0\pmod p & p\equiv7\bmod12,\\
 0\pmod{p^2} & p\equiv5\bmod6,
 \end{cases}\\
 \sum_{n=0}^{p-1}\frac{B_n p_n(1/2)}{14^n}
 &\equiv 0\pmod{p^2}\qquad\left(\left(\frac p7\right)=-1\right).
\end{align*}
\hfill\hyperref[triangle]{\textup{Proof}}
\end{introtheorem}
Section~\ref{triangle} proves the polynomial formula. Proposition~\ref{more48} gives the two weighted sums modulo $p$ and Proposition~\ref{lift48} proves the two stronger congruences.

\begin{introtheorem}[Sun's Conjecture 6.6]\label{all66}
For $p$ odd put $E(z)=\sum_{n=0}^{p-1}c_n z^n d_n(-1/4)^2$. In $\Fp$ one has
\begin{align*}
 L_p(-1/4)=E(1)=E(-1/2)&=0 &&(p\equiv3\bmod4),\\
 E(1/8)&=0 &&(p\equiv5,7\bmod8).
\end{align*}
\hfill\hyperref[squares]{\textup{Proof}}
\end{introtheorem}
The arguments $1,-1/2,1/8$ correspond to the bases $4,-8,32$. The first square sum is due to Guo and Guo \cite[Theorem~1.1]{guo}. Section~\ref{squares} proves all four vanishings.

\section{Proof strategy and dependencies}
The first argument starts with the reversal of \cite[Lemma~3.1]{disc}, which we prove here. At split primes a Jacobi sum supplies the answer. At inert primes we must identify two different tails, and the pairing in Section~\ref{tailproof} carries this out. For the square transforms, extracting the diagonal gives two independent constant terms. The same Legendre average gives a product for the weighted convolutions. At a zero of one factor, Lemma~\ref{wronsk48} evaluates the correction to this product. The cubic congruences of Long and Sun \cite{long48,euler48} then give the extra digit.

\begin{center}
\begin{tikzpicture}[font=\small,>=Stealth,box/.style={align=center,draw=black!58,
  rounded corners=1.25pt,text width=58mm,inner sep=4pt,minimum height=10mm},
  input/.style={box,dashed,draw=citeblue},result/.style={box,draw=black!62,fill=black!6}]
\node[input] (n00) at (-3.48,-0.0){Finite reversal \cite{disc}\\Reproved in Lemma \ref{reverse}};
\node[box] (n01) at (3.48,-0.0){Legendre averages\\Sections \ref{squares} and \ref{triangle}};
\node[box] (n10) at (-3.48,-1.56){Jacobi sums and cubic pairing\\Proposition \ref{tailthm}};
\draw[->] (n00) -- (n10);
\node[result] (n11) at (3.48,-1.56){Square transforms\\Theorem \ref{all66}};
\draw[->] (n01) -- (n11);
\node[result] (n20) at (-3.48,-3.12){Weighted and unweighted sums\\Theorem \ref{A}};
\draw[->] (n10) -- (n20);
\node[input] (n21) at (3.48,-3.12){Cubic congruences\\Long and Sun \cite{long48,euler48}};

\node[box] (w) at (-3.48,-4.68) {Triangular recurrence and\\Wronskian in Lemma \ref{wronsk48}};
\node[result] (c) at (3.48,-4.68) {Weighted convolutions\\Theorem \ref{B}};
\draw[->] (w) -- (c);
\draw[->] (n21) -- (c);
\draw[->] (n01.west) -- (0,0) -- (0,-3.90) -| (w.north);
\end{tikzpicture}
\end{center}
\section{A weighted Delannoy transform}\label{weight}
\begin{lemma}\label{reverse}
Set $T_j=2^j\binom{-1-x}j\binom{N-1}j$. For nonintegral $x$,
\begin{align*}
 L_N(x)&=(-1)^{N-1}N\binom xN\sum_{j<N}\frac{T_j}{x-j},\\
 W_N(x)&=(-1)^{N-1}N\binom xN\sum_{j<N}T_j
 \left(\frac{x}{x-j}+\frac{4(N-x)}{x-1-j}\right).
\end{align*}
\end{lemma}
\begin{proof}
Summation in $k$ first gives $\sum_{k\ge0}d_k(x)z^k=(1+z)^x/(1-z)^{x+1}$.
Thus $d_k(x)=(-1)^kd_k(-1-x)$. After exchanging sums use
$\binom xk\binom kj=\binom xj\binom{x-j}{k-j}$.
For $M=N-1-j$, $u=x-j$, Pascal's identity gives
\[
 \sum_{i=0}^M(-1)^i\binom ui=(-1)^M\binom{u-1}M,\qquad
 \sum_{i=0}^M i(-1)^i\binom ui=(-1)^M u\binom{u-2}{M-1},
\]
where the second sum is zero for $M=0$. The first identity and factorial cancellation give the formula for $L_N$. For the second the multiplier of $T_j$ is
\[
 \frac{4j-3x}{x-j}+\frac{4(N-1-j)}{x-1-j}
 =\frac x{x-j}+\frac{4(N-x)}{x-1-j}.
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{A}, weighted assertions]
Write $A_j=2^j\binom{-x}j\binom Nj$. With $T_{-1}=T_N=0$,
\[
 T_j=A_j\frac{(x+j)(N-j)}{xN},\qquad
 T_{j-1}=-A_j\frac{j^2}{2xN}.
\]
Shift the second sum of Lemma~\ref{reverse} by one. The numerator over $xN(x-j)$ after extracting $A_j$ factors as
\[
 x(x+j)(N-j)-2(N-x)j^2=(x-j)\{xN+(2N-x)j\}.
\]
Since $\sum jA_j/N=d_N(-x)-d_{N-1}(-x)$, the identity follows for nonintegral $x$. Clearing $x$ gives a polynomial identity, hence the stated extension.

For $x=-1/3$ write $x=a+pt$ with $0\le a<p$. Removing $x-a$ from the product for $\binom xp$ gives $\binom xp\equiv t\bmod p$, since the remaining factors cover all nonzero residues. For $z\in\mathbb Z_\ell$ every $\binom zj$ is $\ell$-integral by approximation by ordinary nonnegative integers and continuity of the polynomial. In particular, modulo $p$ the bracket in Theorem~\ref{A} reduces to
\[
 d_{p-1}(1/3)\equiv\sum_{j=0}^{c}\binom cj(-2)^j=(-1)^c,
\]
where $c$ is the least residue of $1/3$. For $p\equiv1\bmod3$ the pair $(t,c)$ is $(-1/3,(2p+1)/3)$ and $c$ is odd. For $p\equiv2\bmod3$ the pair is $(-2/3,(p+1)/3)$ and $c$ is even. This proves the prime congruence.

At every prime $\ell\ne3$ the identity gives integrality of $W_N(-1/3)/N$ since $(2N-x)/x=-6N-1$. At $3$ use the original sum. Both $\binom{-1/3}k$ and $d_k(-1/3)$ have valuation at least $-k-v_3(k!)$. For the latter this follows termwise. Write $s(k)$ for the sum of the base-three digits. By $2v_3(k!)=k-s(k)$ the scaled $k$th term has valuation at least
\[
 3(N-1-k)+s(k)-1-v_3(N)\ge s(N-1)-1-v_3(N).
\]
Adding one increases the digit sum by at most one. If $3\mid N$ the last $v_3(N)$ digits of $N-1$ are all twos. Otherwise $s(N-1)\ge1$ for $N>1$. This proves integrality.
\end{proof}

\begin{proof}[First two inert digits of Theorem~\ref{A}]
Let $p=3m+2$, so $m$ is odd, $a=2m+1$, $x=-1/3=a+pt$, $t=-2/3$.
In the first formula of Lemma~\ref{reverse} the term $j=a$ is
\[
 2^a\binom{-1-x}a\binom xa\binom{x-a-1}m
 \equiv -2^a p(1+t)B\pmod{p^2},\qquad B=\frac{m!^2}{(2m+1)!}.
\]
Indeed the last two factors are $1$ and $-1$ modulo $p$, while
$\binom{m-p(1+t)}{2m+1}\equiv p(1+t)B\bmod p^2$ by removing the vanishing factor. For $j\ne a$, reduction after extracting $p$ leaves a contribution
\[
 -pt I,\qquad I=\sum_{j=0}^m\binom mj\frac{(-2)^j}{m+1+j},
\]
because $-1-x\equiv m$ and $a-j\equiv-(m+1+j)$ modulo $p$.

Let $P(z)=\int_0^z u^m(1-u)^m\,du$ and $Q(z)=\int_0^z u^m(1+u)^m\,du$. These are polynomial primitives with unit denominators. Integration by parts gives $P(1)=B$ and reflection gives $2P(1/2)=B$. Over $\Fp$ the polynomial $(1+v)^p P(v/(1+v))$ has derivative $v^m(1+v)^m$, constant term zero and coefficient $B$ at degree $p$. Thus it equals $Q(v)+Bv^p$. Evaluation at $v=1$ gives $Q(1)=0$ modulo $p$. Now
\[
 2^{m+1}I=P(2)=B-Q(1)\equiv B\pmod p.
\]
Since $2^a\equiv2^{-m}$, the combined expression is $-p2^{-m}B(1+3t/2)=0$ modulo $p^2$.
\end{proof}

\subsection{The split value}\label{split}
We give the details because a Fermat quotient in the binomial derivative must cancel the twist of a Jacobi sum. Put
\[
 F(X,Y)=\sum_{k=0}^{p-1}\binom Xk d_k(Y).
\]
For each $0\le n<p$, exchanging the two sums and applying Vandermonde gives
\[
 F(n,Y)=2^n\sum_{j=0}^n\binom nj\binom Yj=2^n\binom{n+Y}n.
 \tag{*}\label{values}
\]
In particular, this is an interpolation formula in the first argument.

\begin{lemma}\label{splitder}
Let $p=3a+1$, $C=\binom{2a}a$. Then
\[
 L_p(-1/3)\equiv 2^a C(1-pq_p(2)/3)\pmod {p^2}.
\]
\end{lemma}
\begin{proof}
Here $a$ is even. In $\Fp$, put $H_r=\sum_{i=1}^r1/i$ for $r<p$. By \eqref{values},
$F_Y(a,a)=2^a C(H_{2a}-H_a)=0$ by reflection.
The polynomial $F(X,a)$ has degree at most $p-1$ and hence is the sum of $F(n,a)(1-(X-n)^{p-1})$ over $0\le n<p$ in $\Fp[X]$. Differentiating gives
\[
 F_X(a,a)=\sum_{n\ne a}\frac{2^n\binom{n+a}n}{a-n}=-2^a R(-2),\qquad
 R(z)=\sum_{\substack{0\le j\le2a\\j\ne a}}\binom{2a}j\frac{z^{j-a}}{j-a},
\]
since $\binom{n+a}n\equiv(-1)^n\binom{2a}n$.

We have $R(1)=R(-1)=0$ by pairing complementary indices. A useful polynomial identity over $\Fp$ is
\[
 z^p R(z)-(1+z)^p R(-1-z)=
 C\,\frac{(1+z)^p-z^p-1}p,
\]
where division on the right precedes reduction. Indeed $R'(z)=z^{-a-1}(1+z)^{2a}-C/z$. Differentiating the left side cancels the two terms $z^{2a}(1+z)^{2a}$ and leaves $C((1+z)^{p-1}-z^{p-1})$. The difference of the two sides has zero derivative and degree less than $2p$, so is a linear combination of $1,z^p$. It vanishes at $0,-1$, proving the identity. Evaluation at $1$ yields $R(-2)=-Cq_p(2)$. Finally $-1/3=a-p/3$, and both variables may be Taylor expanded modulo $p^2$ since all factorial denominators are units.
\end{proof}

\begin{lemma}\label{jac}
For $p=3a+1$, let $\omega$ be the Teichm\"uller lift of the nonzero residues into $\Zp^\times$, extended by zero. Put $\psi=\omega^{2a}$ and $J=\sum_{u\in\Fp}\psi(u)\psi(1-u)$. Then $J\equiv-\binom{2a}a\bmod p^2$.
\end{lemma}
\begin{proof}
The lift exists uniquely by Hensel's lemma applied to $z^{p-1}-1$. For $u\ne0$ set $t=\omega(u)$. Then $(1-t)^p\equiv\omega(1-u)\bmod p^2$ by the binomial theorem. Expansion and summation over the roots of unity give
\[
 J\equiv(p-1)\sum_{l=0}^{2a}\binom{2ap}{a+l(p-1)}\pmod{p^2}.
\]
All selected indices are even. The central term is congruent to $C=\binom{2a}a$ modulo $p^2$, since in extracting degree $ap$ from $((1+z^p)+((1+z)^p-1-z^p))^{2a}$ the term linear in the second summand contributes nothing. Other terms in the displayed sum pair under $l\mapsto2a-l$. For $l<a$ the index is $lp+a-l$ and the same expansion gives
\[
 \binom{2ap}{lp+a-l}
 \equiv-p\binom{2a}l(-1)^{a-l}\left(1+\frac{a}{a-l}\right)\pmod{p^2}.
\]
Indeed the linear term contains $\binom{p}{a-l}\equiv-p(-1)^{a-l}/(a-l)\bmod p^2$. The sum for $0\le l<a$ of $\binom{2a}l(-1)^{a-l}$ is $-C/2$. With an extra factor $1/(a-l)$ the sum is $-C(H_{2a}-H_a)$ by taking the coefficient of $z^a$ in $-(1+z)^{2a}\log(1+z)$, or equivalently differentiating the upper binomial parameter. The latter sum vanishes modulo $p$. The total before multiplication by $p-1$ is therefore $C+pC$ modulo $p^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{A}, split assertion]
Take a primitive cubic root $\zeta\in\Zp$ and view $J$ as an element of $\mathcal O=\mathbb Z[\zeta]$. Denote conjugation by a bar. We recall why $J\overline J=p$. In the double sum divide the first variable by the second, which can be taken nonzero, to obtain
\[
 J\overline J=\sum_{t\ne0}\psi(t)\sum_{v\ne0,1}\psi((1-tv)/(1-v)).
\]
The inner sum is $p-2$ at $t=1$ and $-1-\psi(t)$ otherwise, by the fractional linear change of variable, which omits precisely $1,t$. Summing and using nontriviality of $\psi,\psi^2$ gives the claim.

Set $\alpha=-\omega(2)^a J$. Pairing $u$ and $1-u$ gives $J\equiv\psi(1/2)^2=\psi(2)\bmod 2\mathcal O$. Thus $\alpha\equiv1\bmod2\mathcal O$ and $\alpha=X+Y\sqrt{-3}$ with integral $X,Y$, using $\sqrt{-3}=1+2\zeta$. Modulo $1-\zeta$, $J\equiv p-2$ and $\alpha\equiv1$, so $X\equiv1\bmod3$. The norm gives $p=X^2+3Y^2$. This fixes $X$ uniquely. Indeed an element of norm $p$ generates an ideal of index $p$ containing $(p)$, by the determinant of multiplication. There are just two such ideals because $z^2+z+1$ splits with distinct roots modulo $p$, and they are exchanged by conjugation. Hence any other representation differs by conjugation and multiplication by a unit. The units are $\pm1,\pm\zeta,\pm\zeta^2$ by the norm form. All representations have $X,Y$ of opposite parity, so reduction modulo $2$ leaves only $\pm1$ as possible units, and the condition modulo $3$ fixes the sign.

Since $\omega(2)^a\equiv2^{ap}\equiv2^a(1-pq_p(2)/3)\bmod p^2$, Lemmas~\ref{splitder} and \ref{jac} give $L_p(-1/3)\equiv\alpha\bmod p^2$. This element is a unit by Lemma~\ref{jac}. From $\alpha+p/\alpha=2X$ one gets $\alpha\equiv2X-p/(2X)\bmod p^2$.
\end{proof}

\subsection{An explicit obstruction at the inert primes}\label{inert}
For $p=3m+2$ write $a=2m+1$, $H_j=\sum_{i=1}^j1/i$ for $j<p$ and
\[
 f(t)=t^m(1-t)^m,\quad P(t)=\int_0^t f(v)\,dv,\quad
 B=P(1)=\frac{m!^2}{(2m+1)!},\quad J(t)=\int_0^t P(v)\frac{dv}v.
\]
These are ordinary polynomial primitives with $p$-integral coefficients. Define
\[
 W(t)=\sum_{i=1}^m\frac{(1-t)^{m-i}}i,\qquad A(t)=\int_0^t v^mW(v)\,dv.
\]
In particular $A(2)=\int_{-1}^1 v^m(1-v)^m\sum_{i=1}^m v^{-i}/i\,dv$, with a polynomial integrand.

\begin{proposition}\label{inertprop}
For $p\equiv2\bmod3$, the remaining digit is
\[
 \frac{L_p(-1/3)}{p^2}\equiv
 \frac{2}{9\cdot 2^{m+1}}\bigl(A(2)+J(-1)\bigr)\pmod p .
\]
\end{proposition}
The polynomial degrees here are at most $2m+1$. We derive the reduction including all boundary terms, since the coefficient of degree $p$ affects it.

\begin{lemma}\label{qvalue}
Put $Q=P(-1)$ and $q=q_p(2)$. Then $J(1)\equiv0\bmod p$ and
\[
 Q\equiv p(J(2)-Bq)\pmod{p^2}.
\]
\end{lemma}
\begin{proof}
The identity $\sum_{j=0}^m(-1)^j\binom mj/(s+j)=m!/(s(s+1)\cdots(s+m))$ follows by partial fractions. Differentiate at $s=m+1$ to obtain $J(1)=B(H_a-H_m)$, zero modulo $p$ by reflection.

Over the rationals set $R(v)=(1+v)^p P(v/(1+v))$. Since $m$ is odd and $p=3m+2$, we have
\[
 R'(v)=\frac{d}{dv}P(-v)+pR(v)/(1+v).
\]
The leading coefficient of $R$ is $B$ in degree $p$, and the constant term is zero. Hence $R(v)\equiv P(-v)+Bv^p\bmod p$. As $R(-1)=0$, this also shows $R(v)/(1+v)$ is a polynomial. Its coefficient at $v^{p-1}$ is $B$. Integrating the differential identity from zero to one, using $2P(1/2)=B$, gives
\[
 Q\equiv pBq-p\int_0^1\frac{P(-v)-Bv^{p-1}}{1+v}\,dv\pmod{p^2}.
\]
Here the displayed integrand has degree at most $p-2$ and is obtained after removing $Bv^{p-1}$ from $R(v)/(1+v)$. Set $\mathcal L(t)=\sum_{i=1}^{p-1}t^i/i$. Substitution $t=-v$ and $P(t)=B-P(1-t)$ evaluate the last integral as
$J(1)-J(2)-B\mathcal L(-1)$. The binomial theorem gives $\mathcal L(-1)\equiv\mathcal L(2)\equiv-2q\bmod p$, by comparing with $(1-t^p-(1-t)^p)/p$. This proves the formula.
\end{proof}

For any polynomial of degree at most $2p-2$ over $\Fp$, let $\mathcal I(g)$ mean evaluation at $2$ of its primitive with constant zero, after deleting the monomial of degree $p-1$ in the integrand.
\begin{lemma}\label{logprimitive}
In $\Fp$ one has
\[
 K:=\mathcal I(f\mathcal L)=J(-1)+2J(2).
\]
\end{lemma}
\begin{proof}
The coefficient of $t^p$ in $P(t)\mathcal L(t)$ is $-J(1)=0$ in $\Fp$. Thus integration of its derivative by $\mathcal I$ gives $P(2)\mathcal L(2)=B\mathcal L(2)$ by Lemma~\ref{qvalue} and reflection. Put $V(t)=P(1-t)/(1-t)$. Since $(1-t)\mathcal L'=1-t^{p-1}$,
\[
 K=\int_0^2 V(t)\,dt-2\int_0^2\frac{V(t)-B}{t}\,dt.
\]
Indeed the second integral multiplied by two is $\mathcal I(t^{p-1}V)$ by deleting its constant-factor contribution and using $2^p=2$ in the field. Now $(V-B)/t=V-P(t)/t$ by reflection, and the integral of $V$ is $J(1)-J(-1)$. This proves the lemma.
\end{proof}
\begin{proof}[Proof of Proposition~\ref{inertprop}]
Let $d=-p/3$, $x=-1/3=-m-1-d$. By Lemma~\ref{reverse},
\[
 L_p(x)=-p\binom xp S,\qquad
 S=\sum_{j=0}^{p-1}
 \frac{(-2)^j\binom{m+d}j(-1)^j\binom{p-1}j}{m+1+j+d}.
\]
The term $j=a$ has denominator $-2d$. In its numerator
$\binom{m+d}a\equiv-dB\bmod p^3$ since the factors other than $d$ occur in opposite pairs and $m$ is odd. Also $(-1)^j\binom{p-1}j\equiv1+3dH_j\bmod p^2$ for all $j<p$. Hence the exceptional term in $2^{m+1} S$ contributes $-2^{p-1}B(1+3dH_a)$ modulo $p^2$.

For the other terms put
\[
 D(t)=\left.\frac{\partial}{\partial u}\sum_{j=0}^{p-1}(-t)^j\binom uj\right|_{u=m},
 \qquad M(t)=\sum_{j=0}^m(-t)^j\binom mj H_j.
\]
We have
\[
 M(t)=H_m(1-t)^m-W(t),\qquad
 D(t)\equiv-(1-t)^m\mathcal L(t)+t^pW(t)\pmod p.
\]
Indeed the coefficient of $t^j$ in $W(t)$ is
$(-1)^j\binom mj(H_m-H_j)$, since $\sum_{i=1}^{m-j}\binom{m-i}j/i$ is the coefficient of $z^{m-j}$ in $-(1-z)^{-j-1}\log(1-z)$, evaluated by parameter differentiation. For the second equality the coefficients below $p$ follow from differentiating $(1-t)^u$. At degree $p+j$ for $0\le j<m$, the first product on the right has coefficient $\sum_{i=j+1}^m(-1)^i\binom mi/(i-j)$ in $\Fp$. This is the coefficient of $z^{m-j}$ in $(-1)^m(1+z)^m(-\log(1+z))$, which cancels the coefficient of $t^j$ in $W$.

Taylor expansion at $d=0$ for $j\ne a$ now gives
\begin{align*}
 2^{m+1} S
 &\equiv -2^{p-1}B(1+3dH_a)+P(2)\\
 &\qquad+d\bigl(\mathcal I(t^mD)+3\mathcal I(t^m M)-J(2)\bigr)\pmod{p^2}.
\end{align*}
Indeed $t^{m+a}$ is the deleted term and the derivative of the denominator reciprocal gives $-J(2)$. Since $\mathcal I(t^{m+p}W)=2A(2)$, the expression in parentheses is $-K-A(2)+3H_m B-J(2)$ modulo $p$. Using $H_a\equiv H_m$, $P(2)=B-Q$ and Lemmas~\ref{qvalue} and \ref{logprimitive} we conclude
\[
 2^{m+1}S\equiv -pJ(2)+\frac p3\bigl(K+A(2)+J(2)\bigr)
 \equiv \frac p3(A(2)+J(-1))\pmod{p^2}.
\]
Finally $\binom xp\equiv-2/3\bmod p$, proving the proposition.
\end{proof}

\subsection{Reduction to a cutoff at one sixth}\label{sixth}
There is also a short form involving only ordinary binomial coefficients. For $p=6r+5$ define
\[
 M_r=\sum_{k=1}^r\frac{\binom hk}{2k}+
 \sum_{k=0}^r\frac{(1-3(-1)^{k+r})\binom hk}{2k+1}.
\]
\begin{proposition}\label{short}
In the notation of Proposition~\ref{inertprop},
\[
 A(2)+J(-1)\equiv B(M_r-q_p(2))\pmod p .
\]
In particular the inert assertion modulo $p^3$ is equivalent to $M_r\equiv q_p(2)\bmod p$.
\end{proposition}
\begin{proof}
All polynomial calculations are in $\Fp$. First we have
\[
 2Bq_p(2)=J(-1)+2J(2).
\]
To see this, $t^pP(1/t)=P(t)$ by reversing the binomial expansion and using $p-(m+1+j)=m+1+(m-j)$. Hence $P(t/(t-1))=(P(t)-Bt^p)/(1-t)^p$ by reflection. It follows by differentiation that
\[
 (1-t)^p J(t/(t-1))=J(t)+J(1-t)+B\mathcal L(t).
\]
Indeed both derivatives equal $(P(t)-Bt^p)/(t(1-t))$. Both sides vanish at $0,1$ since $J(1)=0$, fixing the two possible terms of degrees $0,p$. Evaluate at $t=2$.

Write $T=\sum_{i=1}^m2^i\binom{m+i}i/i$. Since $P(1-u)=B-P(u)$ and $P(u)$ starts at degree $m+1$, the polynomial $P(1-u)/(1-u)^{m+1}$ of degree $m$ equals $B\sum_{i=0}^m\binom{m+i}iu^i$. Integrating after subtracting $B$ and dividing by $u$ gives
\begin{align*}
 BT&=\int_{-1}^1\frac{P(v)/v^{m+1}-B}{1-v}\,dv\\
 &=-J(2)-J(-1)-BH_m+A(2).
\end{align*}
For the last equality use the geometric expansion into $(P(v)-B)/(1-v)$ and $P(v)\sum_{j=1}^{m+1}v^{-j}$. The first term gives $-J(2)$, the term $j=1$ gives $-J(-1)$, and integration by parts handles the rest using $P(-1)=0$.

For integers $n\ge1$ set
\[
 \mathcal U_n(X)=\sum_{j=0}^n\binom Xj(-2)^j,\qquad
 \mathcal V_n(X)=\sum_{j=1}^n\binom Xj(-2)^j/j .
\]
We have $T=\mathcal V_m(m/2)$ since $-m-1=m/2$ in $\Fp$. Moreover
$J(-1)=B\mathcal U'_m(m/2)$. Indeed, as rational functions in $s$,
\[
 \sum_{j=0}^m\binom mj\frac1{s+j}
 =\frac{m!}{s(s+1)\cdots(s+m)}\mathcal U_m(-s).
\]
This follows by comparing residues at $s=-j$, using $\mathcal U_m(j)=(-1)^j$. At $s=m+1$ the left side is $P(-1)=0$ in $\Fp$, and its derivative is $-J(-1)$, proving the assertion.

For odd $n\le m$ put $u_n=\mathcal U'_n(n/2)$, $v_n=\mathcal V_n(n/2)$, and write $\theta_j(X)=(-2)^j\binom Xj$. Pascal's identity gives
\[
 \mathcal U_{n+2}(X+1)=-\mathcal U_n(X)-\theta_{n+1}(X)+\theta_{n+2}(X).
\]
At $X=n/2$ the last two binomial terms are equal, both
$b_k=(-1)^kc_k=\binom hk$ for $k=(n+1)/2$, by the falling factorial formula. Thus $\mathcal U_n(n/2)=0$ for all odd $n\le m$ by induction from $n=1$. Differentiating, using $\theta_{n+2}(X)/\theta_{n+1}(X)=-2(X-n-1)/(n+2)$, gives for $n+2\le m$
\[
 u_{n+2}=-u_n-\frac{2b_k}{n+2},\qquad
 v_{n+2}=v_n-\frac2{n+2}+b_k\left(\frac1{n+1}+\frac1{n+2}\right).
\]
Indeed the second formula follows from Pascal's identity by noting that
$-2\sum_{j=0}^{n+1}\theta_j(X)/(j+1)=(\mathcal U_{n+2}(X+1)-1)/(X+1)$ at $X=n/2$.

Starting with $u_1=-2,v_1=-1$, these recurrences give, as $m=2r+1$,
\[
 u_m=-2\sum_{k=0}^r\frac{(-1)^{k+r}b_k}{2k+1},\qquad
 v_m=-2H_m+H_r+\sum_{k=1}^r\frac{b_k}{2k}+\sum_{k=0}^r\frac{b_k}{2k+1}.
\]
We have $H_m-H_r=-H_h=2q_p(2)$, by pairing the odd indices through $m$ with their even complements modulo $p$ and using $\mathcal L(-1)=H_h$. Therefore
\[
 \frac{A(2)+J(-1)}B
 =T+H_m+q_p(2)+\tfrac32u_m
 =M_r-q_p(2).
\]
This proves the reduction.
\end{proof}

\subsection{A symmetric beta moment for the last inert digit}\label{dualbeta}
We retain $a=2m+1$, $p=3m+2$ and the notation of
Proposition~\ref{short}. All coefficients in this subsection are in
$\Fp$. Put $s=m+1$ and write
\[
 \ell(z)=\sum_{i=1}^m\frac{z^i}i,\qquad
 F(z)=\sum_{i=1}^m\frac{\binom ai}{\binom mi}\frac{z^i}i,\qquad
 \Lambda(g)=[z^m]\frac{(1+z)^a}{1-z}\,g(z).
\]
All denominators are expanded at zero. A single linear
functional gives an alternative criterion with no Fermat quotient.

\begin{proposition}\label{betacrit}
The last digit of the Delannoy sum satisfies
\[
 \frac{9L_p(-1/3)}{2p^2 B}
 \equiv [z^m](1+z)^a\left(\frac{F(z)}{1-z}+\frac{\ell(-z)}{2+z}\right)\pmod p.
\]
Moreover the moment polynomial $F$ admits the representation
\[
 F(z)=B^{-1}\int_0^1 f(x)\ell(xz)\,dx,\qquad
 F\left(\frac{-z}{1-z}\right)\equiv F(z)-\ell(z)\pmod{z^{m+1}}.
\]
\end{proposition}
\begin{proof}
Integrating by parts gives
\[
 \frac1B\int_0^1 x^i f(x)\,dx
 =\prod_{v=1}^i\frac{m+v}{2m+1+v}
 =\frac{\binom ai}{\binom mi}.
\]
The last equality follows from $a=-m-1$ and $m=-a-1$ in the field.
The largest factorial required is $(3m+1)!$. The moment formula follows,
and the reflection $x\mapsto1-x$ proves the second assertion, since
\[
 \ell\left(\frac{-xz}{1-z}\right)
 \equiv\ell((1-x)z)-\ell(z)\pmod{z^{m+1}}
\]
by the logarithm series through degree $m$.

Set $V(i)=\mathcal U_m(i-s)$, where $\mathcal U_m$ is defined in
Section~\ref{sixth}. Integrating the expression for $A(2)$ from $-1$
to $1$ term by term, the positive half contributes
\[
 \sum_{j=0}^m\frac{(-1)^j\binom mj}{s-i+j}
 =\frac{m!}{(s-i)(s-i+1)\cdots(s-i+m)}
 =B\frac{\binom ai}{\binom mi}
\]
for the term with weight $1/i$. The primitive evaluated at $-1$
contributes the same quantity times $(-1)^i V(i)$ by the partial
fraction identity for $\mathcal U_m$, since $s$ is even. By Pascal's
identity,
\[
 V(i)+V(i+1)=2(-2)^m\binom{i-s}m=2^{m+1}\binom{2m-i}m.
\]
As $V(m+1)=1$, telescoping gives
\[
 1-(-1)^iV(i)
 =-2^{m+1}\sum_{k=i}^m(-1)^k\binom{2m-k}m
 =2^{m+1}\sum_{j=0}^{m-i}\binom aj .
\]
For the last equality use $j=m-k$ and
$\binom{m+j}m=(-1)^j\binom aj$. Consequently
$A(2)/B=2^{m+1}\Lambda(F)$.
On the other hand $J(-1)/B=\mathcal U_m'(a)$ by the proof of
Proposition~\ref{short}, because $m/2=a$ in the field. Differentiating
$[z^m](1-2z)^X/(1-z)$ in $X$ at $a$ gives
$-[z^m](1-2z)^a\ell(2z)/(1-z)$. Proposition~\ref{inertprop} now
gives the formula after changing variables in this last coefficient
by $z\mapsto-z/2$, since $-2^{-m-1}(-2)^m=1/2$.
\end{proof}

\begin{proposition}\label{betadifference}
The same digit can be written as
\[
 \frac{9L_p(-1/3)}{2p^2B}
 \equiv[z^m]F(z)\left\{\frac{(1+z)^a}{1-z}
                  -\frac{(1-z)^a}{1-z/2}\right\}\pmod p.
\]
In particular the coefficient of $z^m$ in $F$ makes no contribution.
\end{proposition}
\begin{proof}
Put $\Omega(g)=[z^m](1+z)^a g(z)/(2+z)$ and $\tau(z)=-z/(1+z)$.
Then $\Omega(g\circ\tau)=-\Omega(g)$. Indeed in the extraction of the
residue at zero, the substitution $z=-t/(1+t)$ gives the sign $(-1)^m$
and changes the power of $(1+t)$ to $m-a$. This is $a$ in $\Fp$, so
the corresponding expansions agree through degree $m$. Applying
Proposition~\ref{betacrit} with argument $-z$ now yields
\[
 \Omega(\ell(-z))=2\Omega(F(-z)).
\]
In the last term replace $z$ by $-z$ and use that $m$ is odd.
Both rational factors in braces have value one at zero.
\end{proof}

\subsection{An equivalent identity with one row of Pascal's triangle}\label{dualonerow}
Set
\[
 S=\sum_{j=1}^m\frac{\binom hj}{j\binom mj},\qquad
 D=\sum_{j=1}^m\frac{(-1)^j}{j}\binom hj .
\]
The following criterion separates the two terms of
Proposition~\ref{inertprop} and uses no prime square arithmetic.

\begin{proposition}\label{dualrow}
For each prime $p=3m+2>3$,
\[
 \frac{A(2)}{B}=\frac{S-D}{2},\qquad
 \frac{J(-1)}{B}=-D-H_h
 \quad\text{in }\Fp.
\]
In particular the prime cube assertion is equivalent to
\[
 \sum_{j=1}^m\frac{\binom hj}j
 \left(\frac{1}{\binom mj}-3(-1)^j\right) = 2H_h.
\]
\end{proposition}
\begin{proof}
We start with an integer identity for $1\le i\le n$,
\[
 \sum_{j=0}^{n-i}\binom{2n+1}j=
 \sum_{l=i}^n 4^{n-l}\frac{i}{l}\binom{2l}{l-i}.
\]
Indeed the left side minus four times its value at $n-1$ is
$\binom{2n-1}{n-i}-\binom{2n-1}{n-i-1}$ by Pascal's rule twice.
This difference equals $(i/n)\binom{2n}{n-i}$, and the initial
value at $n=i$ is one. Therefore
\[
 \Lambda(F)=\sum_{l=1}^m\frac{4^{m-l}}l
 \sum_{i=1}^l\binom{2l}{l-i}w_i,\qquad
 w_i=\binom ai\Big/\binom mi .
\]

Put $w_0=1$, $w_{-i}=w_i$ and
$C_l=\sum_{i=-l}^l Y_i$ with $Y_i=\binom{2l}{l-i}w_i$.
The quotients $w_{i+1}/w_i=(i+1/3)/(i+2/3)$ hold on the
whole range $-m\le i<m$, including the negative indices by
reflection. Consequently
\[
 (l-i)(i+1/3)Y_i=(l+i+1)(i+2/3)Y_{i+1}\qquad(-l\le i<l).
\]
Summing gives $\sum_i i^2Y_i=lC_l/3$. But
$\sum_i(l^2-i^2)Y_i=2l(2l-1)C_{l-1}$, so
\[
 l(l-1/3)C_l=2l(2l-1)C_{l-1}.
\]
The initial value $C_0=1$ yields
$C_l=4^l\binom hl/\binom ml$ by successive division, since
$h=-1/2$ and $m=-2/3$ in the field. Removing the central term from
$C_l$ and dividing by two evaluates the inner sum. As
$\binom{2l}l=4^l(-1)^l\binom hl$ in $\Fp$, it follows that
$\Lambda(F)=4^m(S-D)/2$. The first assertion follows from
$A(2)/B=2^{m+1}\Lambda(F)$ and $2^{3m+1}=1$.

Finally, integrating $((1-t)^h-1)/t$ from zero to one gives
$\sum_{j=1}^h(-1)^j\binom hj/j=-H_h$.
Reverse the tail $m<j\le h$ by $j=h-k$ and write $p=6r+5$.
Since $h=3r+2$ and $h-k=-(2k+1)/2$ in the field, that tail is
\[
 -2\sum_{k=0}^r\frac{(-1)^{k+r}}{2k+1}\binom hk
 =\mathcal U_m'(m/2)=J(-1)/B
\]
by the proof of Proposition~\ref{short}. This proves the second
assertion, and the stated criterion follows.
\end{proof}

The two rows can also be cut off at $r$ simultaneously. For
$n\ge0$ write $Q_n(X)=\sum_{j=1}^n(-1)^j\binom Xj/j$.
\begin{proposition}\label{dualtails}
One has
\[
 \frac{2(A(2)+J(-1))}{B}
 = H_m+Q_r(a)-6(-1)^r\sum_{k=0}^r
          \frac{(-1)^k\binom hk}{2k+1}
 \qquad\text{in }\Fp .
\]
Equivalently, the remaining identity is the comparison
$H_a+Q_r(a)=3(H_h+Q_m(h))$ of two complementary binomial tails.
\end{proposition}
\begin{proof}
As a polynomial in $X$ of degree at most $m$,
\[
 \sum_{j=1}^m\frac{\binom Xj}{j\binom mj}=H_m+Q_m(m-X).
\]
Indeed, for $X=c$ with $0\le c\le m$ the right side is
$H_m-H_{m-c}$. The left side vanishes at zero and its increment
from $c-1$ to $c$ for $1\le c\le m$ is
\[
 \sum_{j=1}^c\frac{\binom{c-1}{j-1}}{j\binom mj}
 =\frac{\sum_{j=1}^c\binom{m-j}{m-c}}{c\binom mc}
 =\frac1{m-c+1}.
\]
At $X=h$ we have $m-h=-r-1$, so
\[
 Q_m(m-h)=\sum_{j=1}^m\frac{\binom{r+j}j}j
 =H_m+\sum_{k=1}^r\frac{\binom{m+k}k-1}{k}
 =H_m-H_r+Q_r(a).
\]
For the middle equality, increasing the upper parameter from $k-1$ to $k$ adds
\[ k^{-1}\sum_{j=1}^m\binom{k+j-1}j .\]
Since $H_m-H_r=-H_h$ and $H_m=H_a$, the result follows from
Proposition~\ref{dualrow} and its evaluation of the tail.
\end{proof}

\subsection{A finite logarithm pairing and the inert tail identity}\label{tailproof}

\begin{proposition}\label{tailthm}
For every prime $p=6r+5$, with $m=2r+1$, $a=2m+1$ and $h=3r+2$,
\[
 H_r+Q_m(-1/6)=H_a+Q_r(a)=3\bigl(H_h+Q_m(h)\bigr)
 \qquad\text{in }\Fp .
\]
Consequently $L_p(-1/3)\equiv0\pmod{p^3}$.
\end{proposition}

The first equality follows from the last calculation in
Proposition~\ref{dualtails}, since $-r-1=-1/6$ in $\Fp$.
For the second, we realize the two sums as coefficients of differential
forms. The exponents $1/6$ and $1/2$ lead to two expressions on the
same curve $Y^2=1-X^3$. We first prove the properties of the coefficient
pairing and the algebraic identity on the curve.

\paragraph{Coefficient pairing.}
Work over $\mathcal O=\Zp[\mu_6]$, with residue field $k$ and
Frobenius $\sigma$ satisfying $\sigma(\xi)=\xi^p$ on the sixth roots
of unity. Concretely, adjoining a root of $Z^2+Z+1$ gives this
unramified quadratic extension, and $\sigma$ exchanges its two roots.
Use Laurent series $f=c t^b(1+tF(t))$ with $b\in\mathbb Z$,
$c\in\mathcal O^\times$ and $F\in\mathcal O[[t]]$. We call these
series admissible. Write $\phi_t f=(\sigma f)(t^p)$, acting on
coefficients by $\sigma$, and put
\[
 \Phi_t(f)=\frac{f^p/\phi_t f-1}{p}\bmod p,\qquad
 C_t(f)=\frac{d\log(\phi_t f)}{p}\bmod p .
\]
Here $d\log f=df/f$. Both divisions take place before reduction.
Indeed $f^p/\phi_t f\in 1+p\mathcal O[[t]]$, and the substitution
$t^p$ supplies the factor $p$ in the differential. Both maps send
products to sums, and differentiation gives
\[
 d\Phi_t(f)=d\log f-C_t(f),\qquad
 C_t(f)=(tf'/f)^p\,dt/t
\]
in characteristic $p$. Reductions of series in such formulas are
understood. Define
\[
 \Psi_t(f,g)=\Phi_t(f)d\log g-\Phi_t(g)C_t(f),\qquad
 [f,g]_t=[t^{p-1}dt]\Psi_t(f,g).
\]
The coefficient here is the coefficient of $t^{p-1}$ multiplying $dt$.
It kills exact Laurent differentials over $k$.

\begin{lemma}\label{pairrules}
The pairing is bilinear in multiplicative arguments, alternating,
and zero on a sixth root of unity in either slot. If $f$ and $1-f$
are admissible then $[1-f,f]_t=0$.
Suppose $T=T(t)=c t+O(t^2)$ with integral coefficients and
$c\in\mathcal O^\times$. If $\Psi_T(f,g)$ is regular at $T=0$, then
\[
 [f(T(t)),g(T(t))]_t=c^p[f,g]_T .
\]
\end{lemma}
\begin{proof}
Bilinearity and the assertion about roots of unity follow from the
definitions. The sum of the two differential forms with the arguments
interchanged is $d(\Phi_t(f)\Phi_t(g))$, which proves alternation.
For $j=1,2$ put $\ell_j(Z)=\sum_{i=1}^{p-1}Z^i/i^j$.
The binomial theorem modulo $p^2$ and
$\phi_t f\equiv f^p(1-p\Phi_t(f))\bmod p^2$ give
\[
 \Phi_t(1-f)=\frac{-\ell_1(f)-f^p\Phi_t(f)}{1-f^p},
 \qquad C_t(1-f)=-\frac{f^p}{1-f^p}C_t(f).
\]
These equalities hold in the Laurent field even when $1-f$ vanishes
at the origin. Consequently
\[
 \Psi_t(1-f,f)
 =d\left(\frac{-\ell_2(f)-f^p\Phi_t(f)^2/2}{1-f^p}\right).
\]

For the substitution formula write $B=\Phi_t(T)$ and
$D_f=(Tf'(T)/f(T))^p$. View all series and forms in $T$ below as
pulled back to $t$. Expanding $(\sigma f)(\phi_t T)$ at $T^p$ modulo
$p^2$, with $\phi_t T\equiv T^p(1-pB)$, gives
\[
 \Phi_t(f(T))=\Phi_T(f)+D_f B,\qquad
 C_t(f(T))=C_T(f)-D_f\,dB .
\]
The expansion holds term by term, also for the finitely many
negative powers. Since $C_T(f)=D_f\,d\log T$ and $dD_f=dD_g=0$,
the difference between $\Psi_t(f(T),g(T))$ and the pullback
of $\Psi_T(f,g)$ is
\[
 d\left(D_f B\Phi_T(g)+D_f D_g B^2/2\right).
\]
In a regular form the terms $T^j\,dT$ with $0\le j<p-1$ are exact,
those with $j>p-1$ have order too high, and the term $T^{p-1}\,dT$
contributes the factor $c^p$.
\end{proof}

\paragraph{An identity on the cubic.}
For a cube root of unity $\omega$, set $X=\omega t$,
$Y=(1-X^3)^{1/2}$ with constant term $1$. More generally the
fractional powers of units with constant term $1$ used below are
the unique such roots with constant term $1$. Their coefficients
are integral by successive coefficient comparison since $p>3$.
Suppress the subscript on the pairing.

\begin{lemma}\label{cubicsymbol}
One has
\[
 [Y+X,Y^2(1-Y)]-[Y-X,Y^2(1+Y)]
 =3\left[\frac{1-Y}{1+Y},1-X\right].
\]
\end{lemma}
\begin{proof}
Put
\[
 W=1-X,\quad D=1-Y,\quad U=W+Y,\quad V=W-Y,\quad A=Y+X.
\]
Use $\Delta$ for the difference of an expression and the expression
with $Y$ replaced by $-Y$. All arguments below are admissible for
both signs. In fact $D$ and $1+Y$ have leading terms $X^3/2$ and
$2$, and $V,U$ have leading terms $-X,2$ before the sign change.
The sign $-1$ in either slot can be dropped. Using $Y^2=1-X^3$
gives the factorizations
\[
 1-\frac{V^2}{Y^2D}=-\frac{AUW}{XY^2},\qquad
 1+\frac{YU}{XW^2}=\frac{V^2}{W^2D}.
\]
As $[A,V]=0$, applying Lemma~\ref{pairrules} to the first yields
\[
 [A,Y^2D]=\left[\frac{UW}{XY^2},\frac{V^2}{Y^2D}\right].
\]
The following bilinear expansion exhibits the coefficient $3$:
\begin{align*}
 &\Delta\left[\frac{UW}{XY^2},\frac{V^2}{Y^2D}\right]
 -3\left[\frac{D}{1+Y},W\right]\\
 &\qquad =
 \Delta\left(
 -3[D,Y]-8\left[\frac{W}{Y},\frac{U}{Y}\right]
 +\left[\frac{YU}{XW^2},\frac{V^2}{W^2D}\right]\right).
\end{align*}
For an explicit check, write $x,w,y,d,u,v$ additively for
$X,W,Y,D,U,V$ modulo signs, so $1+Y$ is $3x-d$.
Expanding each bracket as an exterior product, the vector of the
first term before applying $\Delta$ is
$(u+w-x-2y)\wedge(2v-2y-d)$.
Subtract the three terms inside the parentheses on the right,
using $(w-y)\wedge(u-y)$ and
$(y+u-x-2w)\wedge(2v-2w-d)$ for the last two brackets.
The difference after exchanging $u,v$ and replacing $d$ by $3x-d$
and subtracting this exchanged expression is $3(2d-3x)\wedge w$.
All three brackets on the right vanish by Lemma~\ref{pairrules},
using $D+Y=1$, $-W/Y+U/Y=1$ and the second factorization.
This proves the identity.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{tailthm}]
Set $v=(1-t^3)^{1/6}$. For $j=1,3$ define
\[
 \mathcal B_j=\sum_{\omega^3=1}\sum_{\xi^6=1}
 \omega\xi^j[1-\xi v,1-\omega t]_t\quad\text{in }k .
\]
We evaluate these quantities twice. First we claim
\[
 \mathcal B_1=-3\bigl(H_r+Q_m(-1/6)\bigr),\qquad
 \mathcal B_3=-3\bigl(H_h+Q_m(-1/2)\bigr).
\]
Indeed $\prod_{\xi^6=1}(1-\xi v)=t^3$, and
$[t,1-\omega t]_t=0$, so $\xi^j$ can be replaced by $\xi^j-1$.
This removes $\xi=1$. Now $f=1-\xi v$ has unit constant term and
$C_t(f)$ has order at least $p-1$, whereas $\Phi_t(1-\omega t)$
has zero constant term. Thus only $\Phi_t(f)d\log(1-\omega t)$
contributes to the pairing. Through degree $p-1$ the series
$\Phi_t(f)$ equals its constant term plus the primitive with zero
constant term of $d\log f$ through degree $p-2$.
The root sums give
\[
 \sum_{\omega^3=1}\omega\,d\log(1-\omega t)
 =\frac{-3t\,dt}{1-t^3},\qquad
 \sum_{\xi^6=1}(\xi^j-1)d\log(1-\xi v)
 =(v^{-j}-1)d\log(t^3).
\]
For the second identity one can sum the geometric series first
in an indeterminate $v$, then use $1-v^6=t^3$. The nonconstant
part of the corresponding primitive through degree $3m=p-2$ is
\[
 \sum_{i=1}^m\frac{(-1)^i}{i}\binom{-j/6}{i}t^{3i}.
\]
Multiplication by $-3t/(1-t^3)$ therefore contributes
$-3Q_m(-j/6)$ in degree $p-1$.

For the constants write $b_j=\sum_{\xi\ne1}(\xi^j-1)\Phi_t(1-\xi)$
over sixth roots. Since $\xi^p=\xi^{-1}$ and $\ell_1(1)=0$,
\[
 b_1=-\sum_{\xi^6=1}\xi\,\ell_1(\xi)
 =-6\!\!\sum_{\substack{1\le i<p\\i\equiv5\bmod6}}\frac1i=H_r .
\]
The last equality follows by $i=p-6l$ with $1\le l\le r$.
For $b_3$ only $\xi=-1$ contributes, because $1+\omega$ is a
sixth root of unity for $\omega^3=1$ and $\omega\ne1$. Hence
$b_3=-2\Phi_t(2)=\ell_1(-1)=H_h$, the last equality following by
separating the even and odd indices. This proves the claims.

We next compare the two expressions algebraically. With $Y=v^3$,
grouping the factors according to the sign of $\xi^3$ gives
\[
 \mathcal B_3=\sum_{\omega^3=1}\omega
 \left[\frac{1-Y}{1+Y},1-\omega t\right]_t .
\]
For $\mathcal B_1$ use the relation
\[
 [1-b,1-c]=[1-b,1-bc]+[1-bc,1-c]+[1-bc,b].
\]
It follows by applying Lemma~\ref{pairrules} to the complementary
arguments $(1-b)/(1-bc)$ and $b(1-c)/(1-bc)$, then using
$[1-b,b]=0$. Take $b=\xi v$, $c=\omega t$ and group by
$\eta=\xi\omega$. At fixed $\eta$ the products over the three
choices of $\omega$ of $1-b,1-c,b$ are respectively
$1-\eta^3v^3,v^6,\eta^3v^3$. Thus
\[
 \mathcal B_1=\sum_{\eta^6=1}\eta
 \left[1-\eta tv,\frac{v^9}{1-\eta^3v^3}\right]_t .
\]
All nonunit factors here have unit leading coefficient, since
$1-v^3$ begins with $t^3/2$.

Finally put $T=-t/v^2$ and $Y=(1-T^3)^{1/2}=v^{-3}$.
Then $tv=-T/Y$. The first argument $1+\eta T/Y$ has
constant term $1$, so its $\Phi_T$ has no constant term and
its $C_T$ is regular. Hence the form $\Psi_T$ is regular even
when the second argument has a pole. The substitution contributes
$(-1)^p=-1$, absorbed by inverting that argument. It follows that
\[
 \mathcal B_1=\sum_{\eta^6=1}\eta
 [1+\eta T/Y,Y^2(Y-\eta^3)]_T .
\]
The factor $1/Y$ in the first argument may be discarded, since
$[Y,Y\pm1]_T=0$. Pairing $\eta=\omega$ and $\eta=-\omega$
and applying Lemma~\ref{cubicsymbol} with $X=\omega T$ gives
$\mathcal B_1=3\mathcal B_3$ after renaming the parameter.
As $-1/2=h$ in $\Fp$, the two evaluations give the desired
comparison. Propositions~\ref{dualtails} and~\ref{inertprop}
now yield the congruence modulo $p^3$.
\end{proof}

\section{The sums of squares}\label{squares}
The square transform at base $4$ in \cite[Conjecture~6.6]{sun} is due to S. Guo and V.~J.~W. Guo \cite[Theorem~1.1]{guo}. We record a coefficient form which treats all three bases with the same polynomial.
\begin{proposition}\label{square}
For any odd prime let $b=\lfloor p/4\rfloor$ and
$E(z)=\sum_{n=0}^{p-1}c_n z^n d_n(-1/4)^2$. In $\Fp[z]$ one has
\[
 E(z)=[X^bY^b]\bigl((1-X)(1-Y)\bigr)^h
 \bigl((1-X)(1-Y)-z(1+X)(1+Y)\bigr)^h .
\]
If $p\equiv3\bmod4$ then $L_p(-1/4)\equiv E(1)\equiv0\bmod p$.
\end{proposition}
\begin{proof}
Modulo $p$, $d_n(-1/4)^2=d_n(b)^2$ for $n<p$, since either $-1/4$ or $-3/4$ reduces to $b$ and the reflection used in Lemma~\ref{reverse} preserves squares. By symmetry $d_n(b)=d_b(n)=[X^b](1+X)^n/(1-X)^{n+1}$. Multiply two such expressions and use $c_n\equiv(-1)^n\binom hn$. In extracting degree $b<p$ the factor $(1-X)^{-h-1}$ may be replaced by $(1-X)^h$ since $(1-X)^p=1-X^p$ in the field. This gives the formula.
For $p=4b+3$ one has $2b<h$, so the factor $(-2X-2Y)^h$ at $z=1$ forces the coefficient to vanish. For $L_p$ use the least residue $a=3b+2$ of $-1/4$. Interchanging sums gives
\[
 L_p(-1/4)\equiv\sum_{j=0}^a2^j\binom aj^2 2^{a-j}
 =2^a\binom{2a}a\equiv0\pmod p
\]
since $p\le2a<2p$.
\end{proof}
\subsection{An affine moment formula}
The two further bases follow from a change of the averaging variable. Put
\[
 \mathcal M_t g(t)=\operatorname{CT}_{w}\,
 g\left(\frac{2+w+w^{-1}}4\right),\qquad
 \mathcal N_\xi g(\xi)=\operatorname{CT}_{w}\,
 g\left(\frac{w+w^{-1}}2\right).
\]
Here $\operatorname{CT}$ takes the constant Laurent coefficient. Use independent variables for iterated averages. Thus $\mathcal M_t t^j=c_j$, $\mathcal N_\xi \xi^{2j}=c_j$ and odd moments under $\mathcal N$ vanish. The first identity follows by expanding $w^{-j}(1+w)^{2j}/4^j$. In particular $\mathcal M_t g(t)=\mathcal N_\xi g((1+\xi)/2)$.

\begin{lemma}\label{affinemom}
In $\Fp[z]$,
\[
 E(z)=(-1)^b\mathcal N_\xi\mathcal N_\eta
 \big(1+2z+(1-z)\xi+z\eta\big)^h .
\]
\end{lemma}
\begin{proof}
Work first with $z$ indeterminate, and put $a=(1+z)/(1-z)$. To extract the diagonal coefficient in Proposition~\ref{square}, substitute $Y=T/X$ and take the constant term in $X$ followed by $[T^b]$. Writing $U=(X+T/X)/(1+T)$ gives
\[
 E(z)=(1-z)^h [T^b](1+T)^{2h}
 \operatorname{CT}_X (1-U)^h(1-aU)^h .
\]
For $i\le2b$ the coefficient of $U^i$ in the last product equals $\mathcal M_s y^i$ with $y=1+(a-1)s$. Indeed as a formal power series
\[
 \mathcal M_s\frac1{1-u y}
 =\frac{1}{1-u}\sum_{j\ge0}c_j
  \left(\frac{(a-1)u}{1-u}\right)^j
 =\frac1{\sqrt{(1-u)(1-au)}} .
\]
The exponents $-1/2$ can be replaced by $h$ at every degree below $p$. Odd powers of $U$ have zero constant term, and the even powers give $B_jT^j/(1+T)^{2j}$ in degree $2j$. Consequently
\begin{align*}
 E(z)&=(1-z)^h\mathcal M_s\sum_{j=0}^b
 B_j\binom{p-1-2j}{b-j}y^{2j}\\
 &=(-1)^b(1-z)^h\mathcal M_s R(y),\\
 R(y)&=\sum_{j=0}^b(-1)^j\binom bj\binom{b+j}j y^{2j}.
\end{align*}
In the second equality we used $\binom{p-1-2j}{b-j}=(-1)^{b-j}\binom{b+j}{2j}$ in the residue field.

Define $H(u)=\sum_{j=0}^h\binom hj^2u^j$. The following identities hold:
\[
 R(y)=(1+y)^h H\left(\frac{2y}{1+y}\right),\qquad
 H(1-u)=(-1)^hH(u).
\]
For the first, the coefficient of $y^i$ on the right is $\binom hi d_i(h)$. Through degree $h$, the generating function for $d_i(h)$ reduces to
$(1+w)^{-1/2}(1-w)^{-1/2}$, so only even $i=2j$ occur. At those indices
\[
 \binom h{2j}c_j=\frac{(1/4)_j(3/4)_j}{j!^2}
 =(-1)^j\binom bj\binom{b+j}j
\]
since the pair $-b,b+1$ reduces to $1/4,3/4$ in some order. For the second identity the coefficient of $u^j$ in $H(1-u)$ is $(-1)^j\binom hj\binom{2h-j}h$ by Vandermonde's convolution. Use $2h=p-1$ to obtain the claim.

For indeterminates $A,D$, the moment formula gives
\[
 \mathcal M_t(A+Dt)^h=A^h H(-D/A)
 =(-1)^h\mathcal M_t(D+At)^h ,
\]
where the last equality reverses the coefficients of $H$. Combining with reflection of $H$ now gives
\[
 R(y)=(-1)^h\mathcal M_t\big(1+y-(1-y)t\big)^h .
\]
Substitute $y=1+2zs/(1-z)$. We obtain
\[
 E(z)=(-1)^{b+h}2^h\mathcal M_t\mathcal M_s
       \big(1-z+z(1+t)s\big)^h .
\]
Interchange the two coefficients in the $s$ average using the reversal just proved. This cancels $(-1)^h$ and leaves $z(1+t)+(1-z)s$. The substitution $s=(1+\xi)/2$, $t=(1+\eta)/2$ proves the formula. The result is polynomial, so it includes $z=1$.
\end{proof}

\subsection{The two specializations}
The needed identity is the terminating case $(-n,n+1;1,1)$ of Bailey's product formula for $F_4$ \cite{bailey}. We give a proof here, so reduction modulo $p$ requires no analytic continuation. Define the Legendre polynomial by
\[
 P_n(1-2u)=\sum_{j=0}^n(-1)^j\binom nj\binom{n+j}j u^j .
\]
\begin{lemma}\label{legproduct}
For $X=u(1-v)$, $Y=v(1-u)$, one has the identity over $\mathbb Z[u,v]$
\[
 P_n(1-2u)P_n(1-2v)=
 \sum_{k=0}^n(-1)^k\binom nk\binom{n+k}k
 \sum_{i=0}^k\binom ki^2 X^i Y^{k-i}.
\]
\end{lemma}
\begin{proof}
Write $x=1-2u$, $y=1-2v$. The defining coefficients give
$((1-x^2)P_n')'+n(n+1)P_n=0$ by comparison of consecutive terms, and $P_n(1)=1$. The polynomial solutions of this equation have dimension one, since a nonzero solution of degree $d$ must have $d(d+1)=n(n+1)$ by its leading term. It follows also that $P_n(-x)=(-1)^nP_n(x)$.

For $-1<x,y<1$, put $w=xy+\sqrt{(1-x^2)(1-y^2)}\cos\theta$.
Let $\mathcal D=\partial_x((1-x^2)\partial_x)+(1-x^2)^{-1}\partial_\theta^2$. Direct differentiation gives
\[
 \mathcal Dw=-2w,\qquad
 (1-x^2)w_x^2+(1-x^2)^{-1}w_\theta^2=1-w^2 .
\]
Thus $\mathcal D P_n(w)=-n(n+1)P_n(w)$. Averaging over $0\le\theta\le2\pi$ eliminates the second derivative in $\theta$. Odd cosine powers integrate to zero, so the average is a polynomial in $x$, and at $x=1$ it equals $P_n(y)$. The uniqueness just proved gives $P_n(x)P_n(y)$. Averaging a Laurent polynomial in $e^{i\theta}$ extracts its constant term, and
\[
 \frac{1-w}2=
 (\sqrt X-\sqrt Y e^{i\theta})(\sqrt X-\sqrt Y e^{-i\theta}).
\]
The constant term of its $k$th power is the inner sum in the statement. This proves the polynomial identity on an open set, hence identically.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{all66}]\label{proof66}
For $z=-1/2$ the constant in Lemma~\ref{affinemom} vanishes. When $p\equiv3\bmod4$, $h$ is odd and every monomial has an odd exponent in at least one variable. This gives $E(-1/2)=0$.

Next let $z=1/8$ and $p>5$. The affine power in Lemma~\ref{affinemom} is $8^{-h}(10+7\xi+\eta)^h$. Its even moments give
\[
 E(1/8)=(-1)^b(10/8)^h
 \sum_{k=0}^b(-1)^k\binom bk\binom{b+k}k
 \sum_{i=0}^k\binom ki^2(49/100)^i(1/100)^{k-i}.
\]
Indeed, in total degree $2k$ use $\binom{2k}{2i}c_ic_{k-i}=c_k\binom ki^2$ and the evaluation of $\binom h{2k}c_k$ from Lemma~\ref{affinemom}. Apply Lemma~\ref{legproduct} with $u=1/2$ and $v=1/50$. It gives the exact residue
\[
 E(1/8)=(-1)^b(5/4)^h P_b(0) P_b(24/25).
\]
For $p\equiv5,7\bmod8$, $b$ is odd, so the first factor of the polynomial product vanishes. For $p=5$ take the affine power directly. Its constant is zero in $\mathbb F_5$ and the average of $(7\xi+\eta)^2$ is $(49+1)/2=0$ there. The remaining assertions follow from Proposition~\ref{square}.
\end{proof}

\section{A triangular convolution}\label{triangle}
Write $U_p(y)=\sum_{j=0}^{p-1}u_jy^j$, so that $u_j=c_j\sum_{k=0}^{p-1-j}c_k^2$.
\begin{lemma}\label{boundary}
Modulo $p^2$ one has $u_0\equiv(-1)^h$ and, for $1\le j<p$,
\[
 j u_j-(j-1/2)u_{j-1}=-j c_j c_{p-j}^2\equiv
 \begin{cases}0&j\le h,\\-p c_{p-j}/2&j>h.\end{cases}
\]
\end{lemma}
\begin{proof}
Terms $c_k^2$ with $k>h$ vanish modulo $p^2$. For $k\le h$ one has
$c_k^2\equiv(-1)^k\binom hk\binom{h+k}k$ by pairing the factors $(2r-1)^2-p^2$. Summing the right side by Vandermonde gives $\binom{-1}{h}=(-1)^h$.
The equality follows from $jc_j=(j-1/2)c_{j-1}$.
For $1\le r\le h$ one has $B_{p-r} B_r\equiv -2p/r\bmod p^2$. Indeed $(2p-2r)!/p\equiv(p-1)!(p-2r)!\bmod p$, and $(p-s)!\equiv(-1)^s/(s-1)!\bmod p$ by Wilson's theorem. Thus $j c_j c_{p-j}\equiv p/2\bmod p^2$ for $j>h$ after division by $4^p$. For $j\le h$ the square already contains $p^2$.
\end{proof}
\begin{proof}[Proof of the unweighted assertions of Theorem~\ref{B}]
In degrees $0,\ldots,p-2$ the coefficients of
$\mathcal D U_p=((1-y)\,d/dy-1/2)U_p$ agree modulo $p^2$ with those of
$-p y^h(y-1)^h/2$. Indeed the coefficient of $y^{j-1}$ in $y^h(y-1)^h$ for $j>h$ is $(-1)^{p-j}\binom h{p-j}\equiv c_{p-j}$.
Put $R(y)=\sum_{j=1}^hy^j/j$. Applying $\mathcal D$ to
$V=(-1)^h(1-y)^h(1+pR/2)$ gives
\[
 \mathcal D V\equiv(-1)^h(1-y)^h\frac p2\{-1+(1-y)R'(y)\}
 =-\frac p2y^h(y-1)^h\pmod{p^2}.
\]
Both polynomials have degree at most $p-1$. Their constant terms agree, and each next coefficient is determined by division by a unit $j<p$. This proves the polynomial identity.

For $\ell(z)=\sum_{i=1}^{p-1}z^i/i$ we have
$\ell(z)\equiv(1-z^p-(1-z)^p)/p\bmod p$ by binomial expansion. Hence
\[
 R(1/4)=\ell(1/2)+\ell(-1/2)
 \equiv\frac{2-(1+3^p)/2^p}p
 \equiv 2q_p(2)-\frac32 q_p(3)\pmod p.
\]
By quadratic reciprocity $(-3/4)^h\equiv\ch\bmod p$. Squaring and taking the lift with that residue gives
\[
 (-3/4)^h\equiv\ch\left(1+\frac p2 q_p(3)-p q_p(2)\right)\pmod{p^2}.
\]
Multiplication gives the claimed evaluation.
\end{proof}
\subsection{Two additional central binomial weights}
The same averages also apply to the two sums left in \cite[Conjecture~48]{list}. For a unit $m$ modulo $p$ write
\[
 T_p(x,m)=\sum_{n=0}^{p-1}\frac{B_n p_n(x)}{m^n}.
\]
\begin{proposition}\label{more48}
For $p>3$, one has
\begin{align*}
 T_p(-2,96)&\equiv0\pmod p &&(p\equiv7\bmod12\ \text{or }p\equiv5\bmod6),\\
 T_p(1/2,14)&\equiv0\pmod p &&\left(\left(\frac p7\right)=-1\right).
\end{align*}
In particular this gives the requested precision in the class $7\bmod12$ for the first sum. In the two other cases Sun asks for one more power of $p$.
\end{proposition}
\begin{proof}
Put $U=64/m$, $V=16x/m$. In this proof work over $\overline{\Fp}$ and assume $V\ne1$, as holds for the two indicated pairs. By the definition of $p_n(x)$ and $c_j=0$ in the field for $h<j<p$,
\[
 T_p(x,m)=\sum_{i,j=0}^{h}c_{i+j} c_i^2 c_j U^i V^j
 =\mathcal M_s\mathcal M_t(1-Vt)^h(1-Ust)^h .
\]
Indeed $\mathcal M_t t^{i+j}=c_{i+j}$ and $i+j\le2h=p-1$. For any polynomial $G$ of degree at most $2h$,
$\mathcal M_t G=[t^h](t-1)^hG(t)$ by $c_j=(-1)^j\binom hj$ in the field. Reverse the polynomial of degree at most $3h$ in this coefficient, using reciprocal length $3h$. This gives
\[
 T_p(x,m)=\mathcal M_s[t^{2h}](1-t)^h(t-V)^h(t-Us)^h .
\]
Translation $t\mapsto t+V$ preserves the coefficient of $t^{2h}$ since $\binom{j}{p-1}=0$ in the field for $p\le j\le3h$. Expanding the remaining two factors after removing $t^h$ yields
\[
 T_p(x,m)=(1-V)^h\mathcal M_s H\left(\frac{Us-V}{1-V}\right).
\]
Here $H(v)=P_h(1-2v)$ modulo $p$ by the defining binomial formula. The polynomial averaging identity proved in Lemma~\ref{legproduct} now gives
\[
 T_p(x,m)=(1-V)^h P_h(X)P_h(Y),\qquad
 XY=\frac{1+V-U}{1-V},\quad
 (1-X^2)(1-Y^2)=\frac{U^2}{(1-V)^2}.
\]
In passing to the residue field the average uses only powers of two in denominators. The sign of the cosine coefficient is immaterial.

At $(-2,96)$ take $X=0$ and $Y^2=3/4$. For $p\equiv3\bmod4$ parity gives $P_h(0)=0$. For $p\equiv2\bmod3$ use
\[
 P_h(Y)=[t^h](1-2Yt+t^2)^h=[t^{p-1}](t^3-2Yt^2+t)^h.
\]
For the first equality the binomial series of $(1-2Yt+t^2)^{-1/2}$ gives $P_h(Y)$ in degree $h$, as is seen by writing the radicand as $(1-t)^2+2(1-Y)t$ and expanding. Translation by $2Y/3$ removes the quadratic term in the cubic, and the linear term is then $1-4Y^2/3=0$. A polynomial in $t^3$ has zero coefficient in degree $p-1$ here.

At $(1/2,14)$ take $X^2=-63$, $Y^2=-7/9$ and $XY=-7$. Let $s^2=-7$, $X=3s$, $\lambda=(1-3s)/2$, $a=(3-s)/2$ and $\alpha=a-1$. We show $P_h(X)=0$ using an elementary quadratic substitution. For a monic cubic $F$ define $I(F)=[t^{p-1}]F(t)^h$. For
\[
 F(t)=t(t^2+A t+D),\qquad G(v)=v((v-A)^2-4D)
\]
one has $I(F)=I(G)$. In fact put $v=t+A+D/t$. Then
\[
 G(v)^h v'=F(t)^h(1-D/t^2)^p .
\]
On the right the negative shift $-2p$ cannot contribute to degree $p-1$. On the left every monomial $v^j v'$ with $0\le j\le3h$ except $j=p-1$ has a Laurent polynomial primitive, hence zero coefficient there. For $j=p-1$ the coefficient is one by the leading term. This proves the equality.

Apply it to $F(t)=t(t-1)(t-\lambda)$, so $A=-(1+\lambda)$ and $D=\lambda=a^2$. Then $I(F)=(-1)^h H(\lambda)=(-1)^hP_h(X)$. The roots of $G$ are
\[
 0,\quad -(a-1)^2,\quad -(a+1)^2 .
\]
Since $(a+1)^2=\alpha^2(1-\lambda)$, this root set is $\alpha^2$ times the roots of $F(t+1)$. Translation preserves $I$ and scaling the three roots by $\alpha^2$ multiplies $I$ by $\alpha^{2h}$. By quadratic reciprocity $(-7/p)=(p/7)=-1$, so $s^p=-s$ and $\alpha^p\ne\alpha$. Also $\alpha$ is nonzero since $(1-s)(1+s)=8$. Thus $\alpha^{2h}\ne1$ and $I(F)=0$ as claimed.
\end{proof}

\begin{proposition}[A prime-square reduction]\label{paired}
Retain $U,V$ as above and set $D(w)=P_h(1-2Uw)$. Then
\begin{align*}
 2T_p(x,m)&\equiv A_++A_-\pmod{p^2},\\
 A_+&=[t^h](1+t)^h(1-V(1+t))^h D(1+t),\\
 A_-&=[t^h](t-1)^h(1-Vt)^{-h-1}D(t).
\end{align*}
In each class for which Proposition~\ref{more48} gives zero, both $A_\pm$ are divisible by $p$. Thus the prime-square conditions are equivalent to cancellation of $A_+/p$ and $A_-/p$ modulo $p$.
\end{proposition}
\begin{proof}
Write $c_k^\pm=((1\pm p)/2)_k/k!$. For $0\le k<p$, symmetric Taylor expansion of the rising factorial gives
\[
 c_k^2\equiv c_k^+c_k^-,
 \qquad
 2c_{i+j}c_j\equiv c_{i+j}^+c_j^-+c_{i+j}^-c_j^+\pmod{p^2}
\]
in the second formula for $i+j<p$. Indeed the first product is the product of factors $(l+1/2)^2-p^2/4$ divided by $(k!)^2$. The linear terms cancel in the second formula. We have $c_k^-=(-1)^k\binom hk$ and $c_k^+=\binom{h+k}k$. Terms with $i>h$ initially carry $c_i^2\equiv0\bmod p^2$. Thus $D(w)=\sum_{i=0}^h c_i^+c_i^-(Uw)^i$ gives the common polynomial in the two sums. The condition $i+j<p$ is automatic after the replacement, since either $j\le h$ or $i+j\le h$.

The term with $c_{i+j}^-$ is exactly $A_-$ by the binomial series. The other is
\[
 \operatorname{CT}_w (1-w)^{-h-1}(1-V/w)^h D(1/w).
\]
This is the residue at zero after multiplying by $dw/w$. The only other possible pole is at one, since the differential is regular at infinity. Substitute $w=1/v$ and take the negative of the residue at $v=1$. The resulting coefficient is $A_+$. This calculation is over the rationals with unit denominators at $p$. Since $c_k^\pm\equiv c_k\bmod p$ for $k<p$, each coefficient expression separately reduces to $T_p(x,m)$ modulo $p$. This proves the last assertion.
\end{proof}

\subsection{The missing digit of the weighted convolutions}\label{sec:weightedlift}
The two remaining prime-square vanishings follow from a single correction
to the product formula in Proposition~\ref{more48}. We compute the correction
at a zero of one Legendre factor. The resulting derivative is evaluated
using two weighted cubic congruences of Long and Sun.

\begin{proposition}\label{lift48}
For primes $p>3$ we have
\[
 T_p(-2,96)\equiv0\pmod{p^2}\quad(p\equiv5\bmod6),\quad
 T_p(1/2,14)\equiv0\pmod{p^2}\quad\left(\left(\frac p7\right)=-1\right).
\]
\end{proposition}
Here and below we work in the valuation ring of an unramified extension of
$\mathbb Q_p$ when square roots of units are needed. These square roots lift
the corresponding roots in the residue field because $p$ is odd. We use $U=64/m$, $V=16x/m$ and $h=(p-1)/2$. Set $B=1-V$ and suppose $B$ is a unit. Take
\[
 X^2+S^2=Y^2+T^2=1,\qquad
 XY=\frac{1+V-U}{B},\qquad ST=-\frac UB.
\]
The sign in $ST$ fixes one endpoint of the average. In particular, put
\[
 w=\frac{1-XY+ST\xi}{2},\qquad z=-w|_{\xi=1}=\frac VB .
\]
The symmetric average defined before Lemma~\ref{affinemom} satisfies
\[
 \mathcal N_\xi w^k=\mathcal M_s\!\left[\big((Us-V)/B\big)^k\right],
 \qquad s=(1-\xi)/2 .
\]
In particular,
\begin{equation}\label{exactleg48}
 \mathcal N_\xi P_h(1-2w)=P_h(X)P_h(Y)
\end{equation}
by the product formula of Lemma~\ref{legproduct}.

\begin{lemma}\label{expand48}
Over the residue field put $H(w)=\sum_{k=0}^h\binom hk^2 w^k$
as in Proposition~\ref{more48}, and define
\[
 R(w,z)=\sum_{k=0}^h\binom hk^2 w^k
                \sum_{d=1}^{h-k}\frac{z^d}{d\binom hd}.
\]
If $P_h(X)\equiv0\bmod p$, then
\[
 B^{-h}T_p(x,m)\equiv P_h(X)P_h(Y)
 -\frac p2 V^h\mathcal N_\xi R(w,z)\pmod{p^2}.
\]
A residue multiplied by $p$ can be lifted arbitrarily. Here $(a)_j$ denotes the rising factorial $\prod_{i=0}^{j-1}(a+i)$.
\end{lemma}
\begin{proof}
First use the formal identity over the rationals
\begin{align*}
 \sum_{i,j\ge0}c_{i+j}c_i^2c_j U^iV^j t^{i+j}
 =\sum_{k\ge0}c_k^2 t^k(1-Vt)^{-k-1/2}
                           \mathcal M_s\big((Us-V)^k\big).
\end{align*}
In fact the coefficient of $U^iV^jt^{i+j}$ on the right, on setting $k=i+r$, is
\[
 c_i c_{i+j}\binom{i+j}i
 \sum_{r=0}^j(-1)^r\binom jr c_{i+r}.
\]
The sum is $\mathcal M_s(s^i(1-s)^j)=c_i c_j/\binom{i+j}i$.
This last formula follows by taking the ratio of consecutive terms in $j$
using the recurrence for $c_i$, or by induction subtracting the cases
$(i,j-1)$ and $(i+1,j-1)$.

Keep degrees through $2h$ in $t$ and then set $t=1$. Since $c_k^2$ vanishes
modulo $p^2$ for $h<k<p$, only $0\le k\le h$ contribute. Define
\[
 I_k=\sum_{j=0}^{2h-k}\frac{(k+1/2)_j}{j!} V^j.
\]
The formal binomial series gives
\[
 I_k-BI_{k+1}=\frac{(k+3/2)_{2h-k}}{(2h-k)!}\, V^{2h-k}
 \quad(0\le k<h).
\]
For $k=h-d$ the fraction on the right is congruent modulo $p^2$ to
\[
 \frac p2\frac{(-1)^{d-1}(d-1)!\,h!}{(h+d)!}
 \equiv-\frac{p}{2d\binom hd}.
\]
Indeed the factors about $p/2$ have offsets $1-d,\ldots,h$,
and $\binom{h+d}d\equiv(-1)^d\binom hd\bmod p$. Iterating gives
\[
 B^{k-h} I_k\equiv I_h-\frac p2 V^h
 \sum_{d=1}^{h-k}\frac{z^d}{d\binom hd}\pmod{p^2}.
\]
In the main term use $c_k^2\equiv(-1)^k\binom hk\binom{h+k}k\bmod p^2$.
By \eqref{exactleg48} this gives $I_hP_h(X)P_h(Y)$ after dividing by $B^h$.
We have $I_h\equiv1\bmod p$, so the hypothesis removes $I_h$. In the
correction use $c_k^2\equiv\binom hk^2\bmod p$. This proves the lemma.
\end{proof}

\begin{lemma}[An averaged correction at a Legendre zero]\label{wronsk48}
Work over $\overline{\mathbb F}_p$ with $P_h(X)=0$. If $1+XY-ST\ne0$,
then $S\ne0$, $P_h'(X)\ne0$ and
\[
 \mathcal N_\xi R(w,z)=
 -\frac{(-1)^h S^{p-2}}{P_h'(X)}\,
 \frac{SY+XT}{1+XY-ST}\,P_h(Y).
\]
Here $P_h'$ denotes differentiation in the polynomial argument.
\end{lemma}
\begin{proof}
Treat $(X,S)$ and $(Y,T)$ initially as variable points on the two circles,
with derivations
\[
 \partial_\alpha X=-S,\quad \partial_\alpha S=X,\qquad
 \partial_\beta Y=-T,\quad \partial_\beta T=Y
\]
acting trivially on the other circle. These are purely algebraic
derivations. For instance if $\iota^2=-1$ and $v=Y+\iota T$, then
$Y=(v+v^{-1})/2$, $T=(v-v^{-1})/(2\iota)$,
$\partial_\beta=\iota v\,d/dv$. Define
\[
 \mathcal L_\beta=\partial_\beta^2+(Y/T)\partial_\beta+h(h+1),
 \qquad
 \mathcal L_w=w(1-w)\partial_w^2+(1-2w)\partial_w+h(h+1).
\]
The analogous operator $\mathcal L_\alpha$ uses $X/S$.
We shall use the intertwining identity
\[
 \mathcal L_\beta\mathcal N_\xi f(w)=\mathcal N_\xi\mathcal L_w f(w).
\]
For verification write $\xi=(q+q^{-1})/2$ and
$\partial_\theta=\iota q\,d/dq$. On setting $u=1-2w=XY-ST\xi$,
direct differentiation gives
\begin{align*}
 \big(\partial_\beta^2+(Y/T)\partial_\beta+T^{-2}\partial_\theta^2\big)u
 &=-2u,\\
 (\partial_\beta u)^2+T^{-2}(\partial_\theta u)^2&=1-u^2 .
\end{align*}
Apply the chain rule and take the constant Laurent coefficient in $q$,
which kills $\partial_\theta^2$. This proves the identity. All divisions
below are first made in the function field.

Temporarily take $z$ independent of the circles. Direct coefficient
comparison in the definition of $R$ gives
\begin{align}
 \mathcal L_w R&=-z\,\partial_z(z+w)^h,\label{inhom48}\\
 \tfrac12 R-z(1+z)R_z&=zH(w)-z(z+w)^h.\label{first48}
\end{align}
Indeed the coefficient of $w^{k-1}$ in the first line for $1\le k\le h$
is $-k^2\binom hk^2 z^{h-k+1}/((h-k+1)\binom h{k-1})=-k\binom hk z^{h-k+1}$,
and the degree-$h$ term is zero. In the second line successive powers
of $z$ cancel by the ratio $(d-1)/(h-d+1)$ of their coefficients, since
$h+1=1/2$ in the field. The first and last terms give the two terms on
the right, including cancellation when $k=h$.

Write $A=\mathcal N_\xi R(w,z)$, $G=\mathcal N_\xi(z+w)^h$ and
$F=\mathcal N_\xi H(w)=P_h(X)P_h(Y)$. For the rest of the proof specialize
\[
 D=XY-ST,\quad E=SY+XT,\quad z=(D-1)/2,\quad u=E/(1+D),
 \qquad J=A/u .
\]
A subscript $\beta$ or $z$ on $A,G$ denotes the partial derivative before
specialization. A dot denotes the total $\partial_\beta$ after specialization.
We have $\dot z=-E/2=z/u$, $\dot u/u=1/E$, and \eqref{first48} gives
\[
 \dot z A_z=A/E+u(F-G),\qquad
 \dot J=A_\beta/u+F-G .
\]
Take a partial $\beta$ derivative of the averaged \eqref{first48} before
specialization. It gives
$\dot z A_{\beta z}=A_\beta/E+u(\dot F-G_\beta)$.
Thus on differentiating $\dot J$ the two terms involving $A_\beta/E$ cancel,
and \eqref{inhom48} gives
\begin{align*}
 \mathcal L_\beta J
 &=(-z/u+\dot z)G_z+2\dot F+(Y/T)F-2\dot G-(Y/T)G\\
 &=2\dot F+(Y/T)F .
\end{align*}
In the last equality $G$ is a constant times $(ST)^h$ since
$z+w=ST(\xi-1)/2$, and $2h+1=p$. Interchanging the two circles yields
$\mathcal L_\alpha J=2\partial_\alpha F+(X/S)F$ as well.

Crucially $J$ is a Laurent polynomial with exponents in $[-h,h]$
in each circle variable, since $R$ is divisible by $z$, $z/u=-E/2$
and every monomial of $R$ has total degree at most $h$.
At a root $P_h(X)=0$, we obtain $\mathcal L_\beta J=0$. Therefore
\[
 J=J_0 P_h(Y),\qquad J_0=J|_{(Y,T)=(1,0)}.
\]
To see uniqueness, the difference of the two sides vanishes at $v=1$
and satisfies the same homogeneous equation. If nonzero its order $r$
there is at most $2h=p-1$. The coefficient of $(v-1)^{r-2}$ in its
equation is $-r^2$ times its leading coefficient, since $Y/T$ has leading
term $\iota/(v-1)$. This is impossible.

Finally, consider $J_0$ as a function of the first circle before imposing
$P_h(X)=0$, and put $P=P_h(X)$. Its inhomogeneous equation implies
\[
 \partial_\alpha\left[
 S\big(P\partial_\alpha J_0-J_0\partial_\alpha P-P^2\big)\right]=0 .
\]
Indeed $\mathcal L_\alpha P=0$, and the inhomogeneous term multiplied by
$SP$ is $\partial_\alpha(SP^2)$. The bracket is odd under $S\mapsto-S$
because $J_0$ is odd. Its Laurent exponents are between $-p$ and $p$,
and only multiples of $p$ can have derivative zero. Hence it is a constant
times $S^p$. The terms $P\partial_\alpha J_0-J_0\partial_\alpha P$
cancel at the top exponent $2h$. The leading coefficient of $P_h(X)$
as a polynomial in $X$ is $2^{-h}\binom{2h}h$, whose square equals one
in the field. Comparing with $S^p=S(1-X^2)^h$ now gives
\[
 S\big(P\partial_\alpha J_0-J_0\partial_\alpha P-P^2\big)=-(-1)^h S^p .
\]
Since $P_h(\pm1)=(\pm1)^h$, at our root $S\ne0$. The last identity becomes
$S^2J_0P_h'(X)=-(-1)^h S^p$. This proves simplicity and the claimed formula.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{lift48}]
Combining Lemmas~\ref{expand48} and~\ref{wronsk48}, if $P_h(X)\equiv0\bmod p$
and $u=(SY+XT)/(1+XY-ST)$ has unit denominator, then
\begin{equation}\label{reduced48}
 B^{-h}T_p(x,m)\equiv P_h(Y)
 \left(P_h(X)+\frac p2\frac{(-V)^hS^{p-2}u}{P_h'(X)}\right)
 \pmod{p^2}.
\end{equation}
To evaluate the derivative use \eqref{exactleg48} with the two polynomial
arguments both equal to $X$. Averaging powers of $(1-\xi)/2$ gives
the coefficientwise congruence
\[
 P_h(X)^2=
 \sum_{k=0}^h(-1)^k\binom hk\binom{h+k}k c_k(1-X^2)^k
 \equiv\sum_{k=0}^h c_k^3(1-X^2)^k\pmod{p^2}.
\]
Hence for $C(Z)=\sum_{k=0}^h c_k^3 Z^k$ and $Z=1-X^2$ we have
\[
 C(Z)\equiv0,\qquad X P_h(X)P_h'(X)\equiv-X^2 C'(Z)\pmod{p^2}.
\]
The first congruence uses $p\mid P_h(X)$. The derivative in the second
is taken in the polynomial identity before specialization.

For $(-2,96)$ take $X^2=3/4$, $Y=0$, $S=-1/2$, $T=1$. Then
$ST=-U/B$, $Z=1/4$ and $u=1/(2X)$. Proposition~\ref{more48} showed
that $P_h(X)\equiv0\bmod p$ for $p\equiv5\bmod6$.
If $p\equiv11\bmod12$ then $P_h(0)=0$ exactly, and \eqref{reduced48}
already proves the result. If $p\equiv5\bmod12$, Long's proof of
van Hamme's congruence \cite[Theorem~3, (2)]{long48} gives
\[
 6Z C'(Z)+C(Z)=\sum_{k=0}^h(6k+1)\frac{B_k^3}{256^k}
 \equiv(-1)^h p=p\pmod{p^2}.
\]
It follows that $XP_h(X)P_h'(X)\equiv-p/2\bmod p^2$.
In the residue field $(-V)^h=(3/p)=-1$ by quadratic reciprocity and
$S^{p-2}=-2$. Thus $X(-V)^h S^{p-2}u=1$, giving the cancellation
in \eqref{reduced48}.

For $(1/2,14)$ take $s^2=-7$, $X=3s$, $Y=s/3$, $S=8$, $T=-4/3$.
Then $ST=-32/3=-U/B$, $Z=64$ and $u=2/s$. The proof of
Proposition~\ref{more48} gives $P_h(X)\equiv0\bmod p$ for $(p/7)=-1$.
Here Sun's congruence \cite[Theorem~1.3, (1.15)]{euler48} at height one yields
\[
 21 Z C'(Z)+8C(Z)=\sum_{k=0}^h(21k+8)B_k^3\equiv8p\pmod{p^2}.
\]
The removed terms for $h<k<p$ in Sun's full sum are multiples of $p^3$.
Consequently $XP_h(X)P_h'(X)\equiv3p/8\bmod p^2$. This time
$(-V)^h=(-7/p)=-1$, $S^{p-2}=1/8$ and $X(-V)^h S^{p-2}u=-3/4$
in the field. Equation~\eqref{reduced48} proves the result, since $X$
and the derivative are units in both cases.
\end{proof}

\section{Code and reproducibility}
The reference archive for the six manuscripts contains the programs and records for this work; see the reproducibility supplement at Zenodo~\cite{zenodo2026}.

Run the Python 3 programs with assertions enabled. The program
\texttt{verify.py} checks the endpoint identity in 240 cases, the integrality assertion in 119 cases, and the coefficientwise congruence and specializations at 24 primes through 101. The following additional tests treat specific steps of the arguments.
\subsection*{Jacobi sums and the inert evaluation}
Run \texttt{python3 beta\_check.py 20000} to reproduce the checks of Propositions~\ref{betacrit}--\ref{dualtails}. The program builds both binomial rows by successive ratios, evaluates the beta moments and both tails in the residue field, and compares with the original Delannoy sum modulo $p^3$ by recurrence. All $1136$ inert primes through $20000$ passed, as recorded in \texttt{beta\_check.txt}. This confirms the finite instances of the tail comparison. The uniform proof is in Section~\ref{tailproof}. Run \texttt{python3 verify\_steinberg.py} with SymPy and assertions enabled. It reduces the two factorizations in Lemma~\ref{cubicsymbol} modulo $Y^2+X^3-1$ and compares all fifteen coefficients of the exterior product identity over the integers.

The additional script \texttt{verify64.py} uses the three-term recurrence for the Delannoy polynomials to check the original sum directly. It separately computes the cubic Jacobi sum at split primes and checks the beta integrals and the reduced obstruction at inert primes. Execute \texttt{python3 verify64.py 10000} with assertions enabled. No check is used in the proof of Theorem~\ref{A} or Proposition~\ref{inertprop}. In the notation of that proposition the new identity implies $A(2)+J(-1)=0$. We also test the equivalent equality $M_r=q_p(2)$ in $\Fp$ from Proposition~\ref{short}.

\subsection*{The weighted convolutions}
Use \texttt{python3 check48.py} for direct binomial convolutions modulo $p^2$. For $5\le p\le997$ the two product identities modulo $p$ were checked at $166$ and $165$ primes respectively, excluding seven for the second sum. All $86$ and $85$ tests of the two additional prime-square vanishings succeeded. The paired coefficient reduction of Proposition~\ref{paired} is checked separately for $p\le107$. The script \texttt{python3 lift48.py 997} checks the intermediate steps for all applicable primes $5\le p\le997$. In $86$ and $85$ cases respectively it evaluates the correction by symmetric moments, compares it to the derivative formula, checks the weighted cubic consequence and independently reconstructs the original convolution. Neither proof relies on these tests.
\subsection*{Square transforms}
Run \texttt{python3 squares.py}. This computes the Delannoy sums from their three-term recurrence, checks the diagonal expression by finite-field averaging, and compares the affine formula and the Legendre factorization for the indicated specializations. The affine sum is expanded through $107$ and also whenever the constant vanishes. The script checks all $166$ primes from $5$ through $997$. The argument $z=1$ at seven uses the diagonal vanishing directly. At five no division by $25$ is made. The program also checks the case $p=3$ directly. No test is needed in the proof of Theorem~\ref{all66}.

\subsection*{Provenance statement}
ChatGPT and OpenAI Codex assisted with mathematical exploration, the development
of the arguments, drafting, restructuring and computational checks. This
manuscript is intended for author and independent review. No formal
verification or independent human validation is claimed.

\end{document}